\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{{}^{\top}}
\newcommand{\dd}{\,\mathrm d}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\defi}{def}
\newcommand{\SP}{\mathbb S^{d-1}}

\title{Which Invariance Losses Recover Gaussian Latents?\\L1, Powers and Bounded Losses}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Joint-embedding models with a Gaussian target recover Gaussian latent variables up to a rotation if the distance between the embeddings of two views is measured by the squared error. We ask for which other losses this remains true. For latent variables with equal persistence it is true for every power $|v|^r$ with $r\ge1$, for the coordinatewise L1 loss and for the smooth L1 loss, also if a predictor is learned. It is false for $0<r<1$ and for every bounded continuous even loss that is not constant: there every linear encoder can be improved by an arbitrarily small change. For the L1 loss the guarantee is much weaker near the optimum. For an embedding with one coordinate and an excess loss $\varepsilon$ the squared distance to the linear encoders is at most of order $1/\log(1/\varepsilon)$, and this order is attained for two or more latent variables, while it is at most of order $\varepsilon$ for the squared error. If the persistences differ, the loss matters for what is found. A coordinatewise L1 loss singles out the separate latent variables among the linear encoders. For $|v|^r$ with $r\ge1$, $r\ne2$, no linear encoder of all latent variables is a stationary point. The inequality behind the positive results is a short consequence of Borell's inequality. We also give the analogue on the sphere.
\end{abstract}

\section{Introduction}

A joint-embedding model maps two views of a scene to embeddings that should be close, while the law of the embeddings is kept close to a target. LeJEPA \cite{lejepa} uses the standard normal law as the target and the squared error between the embeddings. If the latent variables are normal with equal persistence, every optimal encoder is then a rotation of the latent variables \cite{world}. In practice L1 and smooth L1 losses are common as well. Which losses keep the guarantee belongs to an open direction that is named in \cite[Section 7]{beyond}, where it is suggested that other powers may need targets with heavier tails. The connection between spectral structure and recovery for homogeneous losses is named there as future work. We answer the question of recovery for normal latent variables and the normal target, for the losses described below.

\paragraph{Results.} Let $h$ be an encoder whose embedding is exactly normal.
\begin{itemize}
\item \emph{Recovery} (Theorem \ref{thm:rec}). For $|v|^r$ with $r\ge1$, coordinatewise powers with $r\ge1$ and smooth L1, the minimizers are exactly the linear encoders. This also holds with a learned predictor.
\item \emph{Failure} (Theorem \ref{thm:fail}, Proposition \ref{prop:cubes}). For every continuous loss that grows slower than linearly and whose even part is not constant, no linear encoder is a local minimizer.
\item \emph{Weak stability} (Theorem \ref{thm:stab}). For L1 with one output an excess loss $\varepsilon$ allows a squared distance of order $1/\log(1/\varepsilon)$ to the linear encoders.
\item \emph{Different persistences} (Theorem \ref{thm:diff}). The coordinatewise L1 loss finds the separate latent variables among the linear encoders, and a power of the norm other than the square has no stationary linear encoder of all latent variables.
\item \emph{Sphere} (Theorem \ref{thm:sphere}). For latent variables and embeddings that are uniform on a sphere the minimizers for $r\ge1$ are the orthogonal maps.
\end{itemize}

\paragraph{Previous work.} The inequalities in Theorems \ref{thm:rec}, \ref{thm:diff} (a) and \ref{thm:sphere} are short consequences of rearrangement inequalities, that of Borell \cite{borell} and that of Baernstein and Taylor \cite{bt}, applied to level sets of one-dimensional projections. The equality cases of Borell's inequality are known \cite{mn}. The same step for the squared error, applied to pairs of upper level sets, is used for another objective in \cite{fail}. For a single set of fixed measure, the deficit in Borell's inequality is bounded from below in \cite{eldan} by the first power of the centroid defect up to a logarithm, with constants that depend on the measure. For Theorem \ref{thm:stab} we use a weaker power with constants that are uniform over all level sets. For the squared error, stability bounds with the constant $1/(2\rho(1-\rho))$ are known, also for approximate whitening \cite[Theorem 3]{world} and for other latent spaces \cite[Theorem 4.4]{beyond}, and recovery on the uniform sphere is a case of \cite[Theorem 4.3]{beyond}. New in Theorem \ref{thm:sphere} are the other powers and general increasing $K$. If the persistences are distinct, a sequential form of slow feature analysis finds the separate latent variables, see the discussion in \cite{world}. Theorem \ref{thm:diff} (b) is about a single loss and linear encoders only.

\section{Setting and results}

Let $z\sim N(0,I_n)$ and $z'=\rho z+\sqrt{1-\rho^2}\,\eta$ with an independent $\eta\sim N(0,I_n)$ and $0<\rho<1$. An \emph{encoder} is a measurable map $h:\R^n\to\R^m$, $m\le n$, with $h(z)\sim N(0,I_m)$. It is \emph{linear} if $h(z)=Qz$ almost surely with $QQ\T=I_m$. The loss is $\E\Psi(h(z')-h(z))$. We write $\xi$ and $\xi_m$ for standard normal variables in $\R$ and $\R^m$, $\varphi$ and $\Phi$ for the density and the distribution function of $\xi$, and $\gamma$ for the law of $z$.

\paragraph{The class $\mathcal C$.} It consists of the functions
\begin{equation}\label{eq:class}
\Psi(v)=\int\psi_\omega(\langle v,\theta_\omega\rangle)\dd P(\omega)
\end{equation}
with convex $\psi_\omega:\R\to\R$ and $\theta_\omega\in\R^m\setminus\{0\}$, where the integral converges absolutely for every $v$ and $\E\Psi(\sqrt{2(1-\rho)}\,\xi_m)<\infty$. We say that the \emph{directions span} if no proper subspace contains $\theta_\omega$ for almost all $\omega$ for which $\psi_\omega$ is not affine. Examples with this property are $|v|^r$ for $r\ge1$, as a mean of $|\langle v,\theta\rangle|^r$ over the sphere, $\sum_i|v_i|^r$ for $r\ge1$, and the coordinatewise smooth L1 loss.

\begin{theorem}[Recovery]\label{thm:rec}
Let $\Psi\in\mathcal C$ with directions that span.
\begin{enumerate}
\item[(a)] The minimizers of $\E\Psi(h(z')-h(z))$ over all encoders are exactly the linear encoders.
\item[(b)] If all $\psi_\omega$ are even, then $\E\Psi(h(z')-g(z))\ge\E\Psi(\sqrt{1-\rho^2}\,\xi_m)$ for every encoder $h$ and every measurable $g$, with equality only for $h(z)=Qz$ and $g=\rho h$. So with any learned predictor $g=f(h(z))$ the same encoders are optimal.
\end{enumerate}
If the directions do not span, some nonlinear encoder has the same loss as the linear ones.
\end{theorem}

\begin{theorem}[Failure]\label{thm:fail}
Let $\Psi$ be continuous with $\Psi(v)=o(|v|)$ for $|v|\to\infty$, and let its even part not be constant. Examples are $|v|^r$ with $0<r<1$ and every bounded, continuous and even loss that is not constant. For all $m\le n$ and every linear encoder $Qz$ there are encoders $h_\delta$ with $\sup|h_\delta-Qz|\to0$ and a strictly smaller loss.
\end{theorem}

\begin{proposition}[Large gain]\label{prop:cubes}
If $m<n$ and $0<r<1$, the infimum of $\E|h(z')-h(z)|^r$ divided by its value at linear encoders tends to 0 as $\rho\to1$.
\end{proposition}

\begin{theorem}[Stability for L1]\label{thm:stab}
Let $m=1$, $\varepsilon=\E|h(z')-h(z)|-\E|\sqrt{2(1-\rho)}\,\xi|$ and $D=1-|\E\,z\,h(z)|^2$. This is the squared distance of $h$ to the linear functions in $L^2$, and the squared distance to the linear encoders is between $D$ and $2D$.
\begin{enumerate}
\item[(a)] $D\le C/\log(2+\rho(1-\rho)/\varepsilon)$ with a universal constant $C$.
\item[(b)] For $n\ge2$ and fixed $\rho$ this is sharp up to the constant: there are encoders $h_a$ with $D\ge ca^2$ and $\varepsilon\le\frac Ca\,e^{-1/(8a^2)}$ as $a\to0$, where $c,C>0$ may depend on $\rho$.
\end{enumerate}
For the squared error with the excess $\varepsilon$ one has $D\le\varepsilon/(2\rho(1-\rho))$, compare \cite[Theorem 3]{world}.
\end{theorem}

\begin{theorem}[Different persistences]\label{thm:diff}
Let $z_i'=\rho_iz_i+\sqrt{1-\rho_i^2}\,\eta_i$ with $1>\rho_1\ge\dots\ge\rho_n>0$.
\begin{enumerate}
\item[(a)] For $m=1$ and every convex $\psi$ that is not affine and has a finite loss at linear encoders, the minimizers of $\E\psi(h(z')-h(z))$ are exactly $h(z)=\langle u,z\rangle$ with $|u|=1$ and $u_i=0$ whenever $\rho_i<\rho_1$.
\item[(b)] Let the $\rho_i$ be distinct and $\Psi(v)=\sum_i\chi(v_i^2)$ with an increasing, concave $\chi$ that is not affine, for example L1 or smooth L1. Among the linear encoders the minimizers are exactly $(z_1,\dots,z_m)$ up to order and signs. For the squared error all rotations of this encoder have the same loss.
\item[(c)] Let $m=n\ge2$ and $\Psi=|v|^r$ with $r\ge1$, $r\ne2$, and let the $\rho_i$ not all be equal. Then no linear encoder is a stationary point: there is a smooth flow of maps of $\R^n$ that preserve the normal law along which the derivative of the loss is not 0. So no linear encoder is a local minimizer, not even with respect to the supremum norm.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sphere]\label{thm:sphere}
Let $z$ be uniform on $\SP$, $d\ge2$, and let $(z,z')$ have the density $K(\langle z,z'\rangle)$ with respect to the product law, where $K$ is bounded and strictly increasing. Let $h:\SP\to\SP$ preserve the uniform law, and let $\Psi$ be $|v|^r$ or $\sum_i|v_i|^r$ with $r\ge1$. The minimizers of $\E\Psi(h(z')-h(z))$ are exactly $h(z)=Qz$ with $Q\in O(d)$.
\end{theorem}

\section{Borell's inequality with a remainder}

For measurable $F,G:\R^n\to[0,1]$ that are not almost surely 0 or 1 let $S=\E F(z)G(z')$, and let $S^*$ be the value for the indicators of two parallel half-spaces with the same orientation and the same means. Borell's inequality is $S\le S^*$. We use a form with a remainder that is proved by stochastic calculus as in \cite{eldan}.

Let $W$ be a Brownian motion in $\R^n$, $M_t=\E[F(W_1)\mid W_t]$, $N_t$ the same for $G$, $a_t=\Phi^{-1}(M_t)$, $b_t=\Phi^{-1}(N_t)$, $I=\varphi\circ\Phi^{-1}$,
\[
V_t=\sqrt{1-t}\,\frac{\nabla M_t}{I(M_t)},\qquad U_t=\sqrt{1-t}\,\frac{\nabla N_t}{I(N_t)},\qquad\sigma_t=\frac{\rho-t}{1-t},
\]
and let $K_\sigma$ be the density of two standard normal variables with correlation $\sigma$.

\begin{lemma}\label{lem:borell}
$|V_t|,|U_t|\le1$ and
\begin{equation}\label{eq:rem}
S^*-S=\E\int_0^\rho\frac{K_{\sigma_t}(a_t,b_t)}{2(1-t)}\Bigl[|V_t-U_t|^2+(1-\sigma_t)(2-|V_t|^2-|U_t|^2)\Bigr]\dd t .
\end{equation}
If $S=S^*$, then $F$ and $G$ are almost surely indicators of parallel half-spaces with the same orientation.
\end{lemma}
\begin{proof}
If $W_t=w$, then $\sqrt{1-t}\,\nabla M_t=\E[\xi_n\tilde F(\xi_n)]$ with $\tilde F(x)=F(w+\sqrt{1-t}\,x)$. For a unit vector $e$ and a given mean of $\tilde F$ the value $\E[\langle\xi_n,e\rangle\tilde F(\xi_n)]$ is largest exactly for the indicator of a half-space $\{\langle x,e\rangle>c\}$, where it is $I(\E\tilde F)$. So $|V_t|\le1$, and $|V_0|=1$ if and only if $F$ is almost surely the indicator of a half-space with the inner normal $V_0$.

Write $z=W_\rho+\sqrt{1-\rho}\,\zeta$ and $z'=W_\rho+\sqrt{1-\rho}\,\zeta'$ with independent standard normal $\zeta,\zeta'$. So $S=\E M_\rho N_\rho$. Let $J_\sigma(x,y)$ be the probability that two standard normal variables with correlation $\sigma$ are below $\Phi^{-1}(x)$ and $\Phi^{-1}(y)$, and $u(t,x,y)=J_{\sigma_t}(x,y)$. Then $u(\rho,x,y)=xy$ and $u(0,M_0,N_0)=S^*$. With $K=K_\sigma(\Phi^{-1}(x),\Phi^{-1}(y))$ we have $I(x)^2J_{xx}=I(y)^2J_{yy}=-\sigma K$, $I(x)I(y)J_{xy}=K$, $\partial_\sigma J=K$ and $\sigma_t'=-(1-\sigma_t)/(1-t)$. By It\^o's formula the drift of $u(t,M_t,N_t)$ is
\[
\frac K{1-t}\Bigl[-(1-\sigma)-\frac\sigma2(|V|^2+|U|^2)+V\cdot U\Bigr]=-\frac K{2(1-t)}\Bigl[|V-U|^2+(1-\sigma)(2-|V|^2-|U|^2)\Bigr].
\]
The derivatives $J_x,J_y$ are in $[0,1]$, and the gradients of $M_t$ and $N_t$ are bounded for $t\le\rho$. So the stochastic integral is a martingale, and \eqref{eq:rem} follows for upper limits $t<\rho$ and by continuity for $\rho$.

If $S=S^*$, the integrand vanishes for almost all $t$, and by continuity at $t=0$. So $V_0=U_0$ and $|V_0|=1$.
\end{proof}

For sets $A,B$ let $\defi(A,B)=S^*-S$ for the indicators, and $\defi(A,B)=0$ if one of the measures is 0 or 1.

\section{Recovery}

\begin{proof}[Proof of Theorem \ref{thm:rec} (a)]
By convexity $|\psi_\omega'(0)|\,|\langle v,\theta_\omega\rangle|\le\sum_\pm|\psi_\omega(\pm\langle v,\theta_\omega\rangle)-\psi_\omega(0)|$ for a subgradient $\psi_\omega'(0)$. So $\psi_\omega(0)$ and $\psi_\omega'(0)|\theta_\omega|$ are integrable in $\omega$. The linear parts have mean 0, since $h(z')-h(z)$ has mean 0. So we can subtract the tangents at 0 and integrate the nonnegative remainders slice by slice.

Let $|\theta|=1$, $f=\langle h,\theta\rangle\sim N(0,1)$, $f'=f(z')$ and $A_\tau=\{f>\tau\}$, and let $\psi$ be convex. Up to an affine function $\psi(v)$ is $\int_{(0,\infty)}(v-s)_+\dd\psi''(s)+\int_{(-\infty,0]}(s-v)_+\dd\psi''(s)$ with the measure $\psi''$, and
\[
(x-y-s)_+=\int1\{x>\tau+s,\ y\le\tau\}\dd\tau,\qquad(s-x+y)_+=\int1\{x\le\tau+s,\ y>\tau\}\dd\tau .
\]
The probabilities of both events differ from $-\PP(f'>\tau+s,f>\tau)$ by terms that depend only on the law of $f$. So
\begin{equation}\label{eq:slice}
\E\psi(f'-f)-\E\psi(\sqrt{2(1-\rho)}\,\xi)=\int\dd\psi''(s)\int\defi(A_{\tau+s},A_\tau)\dd\tau\ge0 .
\end{equation}
If this is 0 and $\psi$ is not affine, then for some $s$ and almost all $\tau$ the set $A_\tau$ is a half-space of measure $\Phi(-\tau)$, by Lemma \ref{lem:borell}. Half-spaces that are nested are parallel with the same orientation. So $A_\tau=\{\langle u,z\rangle>\tau\}$ with one unit vector $u$, and $f=\langle u,z\rangle$. If the directions span, this holds for $m$ linearly independent ones, so $h=Qz$, and the law of $h$ gives $QQ\T=I_m$. Conversely all linear encoders have the same loss, and the excess is 0 for them.

If the directions do not span, they lie in $e^\perp$ for a unit vector $e$, apart from affine slices. Take $h=Qz$ and replace its component $x=\langle h,e\rangle$ by $x\sgn(|x|-1)$. This changes neither the law nor the loss, but the encoder is not linear.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:rec} (b)]
We may assume that the loss is finite. Let $k=\langle g,\theta\rangle$ and let $k^*$ be its nondecreasing rearrangement on $(\R,\gamma_1)$, $\gamma_1=N(0,1)$. As for \eqref{eq:slice}, $\E\psi(f(z')-k(z))\ge\E\psi(z_1'-k^*(z_1))$. Given $z_1$, $z_1'-k^*(z_1)$ has the law of $\sqrt{1-\rho^2}\,\xi+\rho z_1-k^*(z_1)$. The function $c\mapsto\E\psi(c+\sqrt{1-\rho^2}\,\xi)$ is finite, since $1-\rho^2<2(1-\rho)$ and $\E\psi(\sqrt{2(1-\rho)}\,\xi)<\infty$ for almost all slices. It is even, and it is strictly convex for a $\psi$ that is not affine, since its second derivative is the convolution of $\psi''$ with a normal density. So the loss is at least $\E\psi(\sqrt{1-\rho^2}\,\xi)$, with equality only for $k^*(x)=\rho x$. Then all level sets of $k$ have measures in $(0,1)$, and the case of equality in Lemma \ref{lem:borell} gives $f=\langle u,z\rangle$ and $k=\rho\langle u,z\rangle$. If the directions span, this holds for $m$ linearly independent ones, so $h=Qz$ and $g=\rho h$.
\end{proof}

\section{Failure for slowly growing losses}

\begin{proof}[Proof of Theorem \ref{thm:fail}]
The pair $(z,z')$ is exchangeable, so only the even part of $\Psi$ matters. Let $\Psi$ be even. By a rotation we may assume $Qz=(z_1,\dots,z_m)=:x$. The function $F(v)=\E\Psi(v+\sqrt{1-\rho^2}\,\xi_m)$ is smooth and $o(|v|)$. It is not constant, since the convolution with a normal density is injective on continuous functions of polynomial growth. A convex function that is $o(|v|)$ is constant. So $\partial_e^2F(v)<0$ for some $v$ and some unit vector $e$. Put $p=v/(1-\rho)$.

Let $I$ be a cube of side $\delta$ at $p$ with one axis along $e$. Let $T$ be the map that moves only the coordinate along $e$, from its interval to the adjacent interval of the same normal measure by the quantile map. Let $S=T$ on $I$, $S=T^{-1}$ on $T(I)$ and the identity elsewhere. Then $h_\delta=S(x)$ is exactly normal and $|S-\mathrm{id}|=O(\delta)$. Let $\pi=\PP(x\in I)$, which is of order $\delta^m$, $B=I\cup T(I)$, and let $q$ be the density of $(x,x')$ relative to the product law. Since $\Psi$ and $F$ are even,
\[
\E\Psi(h_\delta(z')-h_\delta(z))-\E\Psi(x'-x)=2\,\E\bigl[1_B(x)\bigl(F(Sx-\rho x)-F(x-\rho x)\bigr)\bigr]+R,
\]
\[
R=\E\bigl[1_B(x)1_B(y)\,q(x,y)\bigl(\Psi(Sy-Sx)-\Psi(y-Sx)-\Psi(Sy-x)+\Psi(y-x)\bigr)\bigr]
\]
with independent $x,y$ with the law $N(0,I_m)$ in $R$. We pair $x\in I$ with $Tx$. The sum of the two differences is
\[
F(Tx-\rho x)+F(x-\rho Tx)-F(x-\rho x)-F(Tx-\rho Tx)=\rho\iint\partial_e^2F(y_\alpha-\rho y_\beta)\dd\alpha\dd\beta,
\]
where $y_\alpha,y_\beta$ run over the segment from $x$ to $Tx$. So the first term is $2\rho\,\delta^2\pi\,(\partial_e^2F(v)+o(1))$, as the length of the segment is $\delta(1+o(1))$. $S$ preserves the normal law on $B$. So for constant $q$ the four parts of $R$ cancel. As $q$ varies by $O(\delta)$ on $B\times B$, $|R|\le C\delta\pi^2w(C\delta)$ with the oscillation $w$ of $\Psi$ near 0, $w(t)\to0$ for $t\to0$. Hence $R/(\delta^2\pi)=O(\delta^{m-1}w(C\delta))\to0$, and the change is negative for small $\delta$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:cubes}]
Let $\epsilon=\sqrt{2(1-\rho)}$. The value at linear encoders is $c\,\epsilon^r$.

\emph{Cubes.} For $j=0,1,\dots$ split $[0,1)^n$ into $2^{mnj}$ cells of side $2^{-mj}$ and $[0,1)^m$ into $2^{mnj}$ cells of side $2^{-nj}$, and match the cells of level $j+1$ in matched cells of level $j$ by bijections. The limit $G:[0,1)^n\to[0,1)^m$ preserves the uniform law. Points in the same cell of level $j$ have images at a distance of at most $\sqrt m\,2^{-nj}$. If $u,u'$ are uniform and are separated by any given hyperplane $\{u_i=x\}$ with a probability of at most $C\epsilon$, they are in different cells of level $j$ with a probability of at most $C\epsilon2^{mj}$. So
\[
\E|G(u')-G(u)|^r\le C\sum_j2^{-nrj}\min(1,\epsilon2^{mj})=O\bigl((\epsilon+\epsilon^{nr/m})\log(1/\epsilon)\bigr)=o(\epsilon^r),
\]
as $r<1<n/m$.

\emph{Normal variables.} Fix $R$ and let $E$ be the event that $(z_1,\dots,z_m)\in[-R,R]^m$. Off $E$ put $h(z)=(z_1,\dots,z_m)$. On $E$ map $z_1,\dots,z_m$ by their distribution functions conditioned to $[-R,R]$ and the other coordinates by $\Phi$ to the cube, apply $G$, and go back to $[-R,R]^m$ by the inverse conditioned distribution functions, which are Lipschitz. Then $h(z)\sim N(0,I_m)$. Pairs with both points in $E$ contribute $o(\epsilon^r)$. Pairs with one point in $E$ have a probability of $O(\epsilon)$ and contribute $O(\epsilon^{1-1/p})$ for every $p>1$ by H\"older's inequality, which is $o(\epsilon^r)$. The other pairs contribute at most $C\epsilon^r\sqrt{\PP(E^c)}$ with $C$ independent of $R$. Let $\rho\to1$ and then $R\to\infty$.
\end{proof}

\section{Stability for the L1 loss}

Let $v_\tau=\E\,z\,1\{h>\tau\}=\varphi(\tau)V_\tau$. By the first part of the proof of Lemma \ref{lem:borell} $|V_\tau|\le1$. Since $\E\,z\,h=\int v_\tau\dd\tau$,
\begin{equation}\label{eq:D}
D=\iint\varphi(\tau)\varphi(\tau')\,(1-V_\tau\cdot V_{\tau'})\dd\tau\dd\tau' .
\end{equation}
By \eqref{eq:slice} for $\psi=|\cdot|$, $\varepsilon=2\int\defi(A_\tau,A_\tau)\dd\tau$.

\begin{lemma}\label{lem:one}
With $G_0(\tau)=\varphi(\tau)^2-|v_\tau|^2$ we have $\defi(A_\tau,A_\tau)\ge\frac12\rho(1-\rho)\,G_0(\tau)^2$.
\end{lemma}
\begin{proof}
For $F=G=1_{A_\tau}$ we have $V_t=U_t$ in \eqref{eq:rem}, $\frac{1-\sigma_t}{1-t}=\frac{1-\rho}{(1-t)^2}\ge1-\rho$ and $K_\sigma(a,a)\ge\varphi(a)^2$. So $\defi\ge(1-\rho)\int_0^\rho G(t)\dd t$ with $G(t)=\E\bigl[I(M_t)^2-(1-t)|\nabla M_t|^2\bigr]\ge0$ and $G(0)=G_0(\tau)$. Since $(I^2)''=2(a^2-1)$ with $a=\Phi^{-1}$, It\^o's formula gives $\frac{\mathrm d}{\mathrm dt}\E I(M_t)^2=\E(a_t^2-1)|\nabla M_t|^2$ and $\frac{\mathrm d}{\mathrm dt}\E|\nabla M_t|^2=\E|\nabla^2M_t|^2$. So
$G'(t)=\E\bigl[a_t^2|\nabla M_t|^2-(1-t)|\nabla^2M_t|^2\bigr]\ge-\E|\nabla^2M_t|^2=-\sum_kk(k-1)t^{k-2}w_k$, where $w_k$ is the weight of $1_{A_\tau}$ in degree $k$ of the Hermite expansion, $\sum_{k\ge1}w_k\le\frac14$. For $t\le\frac14$ this is at least $-\frac12$, since $k(k-1)4^{2-k}\le2$ for $k\ge2$. As $G_0\le\frac1{2\pi}<\frac14$, we get $G\ge\frac12G_0$ on $[0,\min(\rho,G_0)]$. So the integral is at least $\frac12G_0\min(\rho,G_0)\ge\frac12\rho\,G_0^2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:stab} (a)]
Let $\delta=\varepsilon/(\rho(1-\rho))$. Since $D\le1$ we may assume that $\delta$ is small. Let $L=\log(1/\delta)$ and $R^2=L/64$. By Lemma \ref{lem:one} $\int G_0^2\dd\tau\le\delta$. Call $\tau$ \emph{good} if $|\tau|\le R$ and $G_0(\tau)\le\delta^{1/4}$. The others have a normal measure of at most $\delta^{1/2}+2\delta^{1/128}$. For good $\tau$ we have $\varphi(\tau)^2\ge\frac1{2\pi}\delta^{1/64}$, so $1-|V_\tau|\le G_0(\tau)/\varphi(\tau)^2\le C\delta^{1/8}$. Let $u_\tau=V_\tau/|V_\tau|$ and $H_\tau=\{\langle x,u_\tau\rangle>\tau\}$. Then
\[
\varphi(\tau)(1-|V_\tau|)=\E\,|\langle z,u_\tau\rangle-\tau|\,1_{A_\tau\triangle H_\tau}\ge c\,\gamma(A_\tau\triangle H_\tau)^2,
\]
since $\gamma(A_\tau)=\gamma(H_\tau)$, and with $\varphi(\tau)(1-|V_\tau|)\le G_0(\tau)/\varphi(\tau)\le C\delta^{1/4-1/128}$ we get $\gamma(A_\tau\triangle H_\tau)\le C\delta^{3/32}$.

Let $\tau<\tau'$ be good. The inclusion $A_{\tau'}\subset A_\tau$ gives $\gamma(H_{\tau'}\setminus H_\tau)\le C\delta^{3/32}$. Let $\alpha$ be the angle between $u_\tau$ and $u_{\tau'}$ and $T=\max(|\tau|,|\tau'|)\le R$. If $\cos\alpha\ge0$ and $\alpha>0$, the set $H_{\tau'}\setminus H_\tau$ contains, in coordinates with $u_{\tau'}=e_1$ and $u_\tau=\cos\alpha\,e_1+\sin\alpha\,e_2$, the set $\{T<x_1<T+1,\ x_2\le-(2T+1)/\sin\alpha\}$, which has a measure of at least $\varphi(T+1)\,\Phi(-(2T+1)/\sin\alpha)$. If $\cos\alpha<0$, it is the intersection of two half-spaces whose inner normals have a positive scalar product. So its measure is at least the product of their measures, hence at least $\Phi(-R)^2\ge c\,\delta^{1/20}$, which is excluded for small $\delta$. So $\Phi(-(2T+1)/\sin\alpha)\le C\delta^{1/16}$, hence $\sin^2\alpha\le C(1+T)^2/L$, and $|u_\tau-u_{\tau'}|^2\le C(1+T)^2/L$. Since $1-V_\tau\cdot V_{\tau'}\le C\delta^{1/8}+\frac12|u_\tau-u_{\tau'}|^2$, \eqref{eq:D} gives $D\le C/L$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:stab} (b)]
Let $f_0(x)=x_1/(1-ax_2)$ for $|x_2|<\frac1{2a}$ and $f_0=x_1$ elsewhere, and let $h_a$ be $f_0$, transformed monotonically to the law $N(0,1)$. A level set $\{f_0>c\}$ agrees for $|x_2|<\frac1{2a}$ with the half-space $\{x_1+acx_2>c\}$. So it differs from a half-space only on a set of measure at most $2\Phi(-\frac1{2a})$. Both $S$ and $S^*$ change by at most twice this amount if the set is replaced by the half-space, for which the deficit is 0. So $\defi(A_\tau,A_\tau)\le C\,e^{-1/(8a^2)}$. Integrate this over $|\tau|\le\frac1{2a}$, and use $\defi(A_\tau,A_\tau)\le2\Phi(-|\tau|)$ for the other $\tau$. The normals $(1,ac)$ for $\tau\in[\frac12,1]$ and for $\tau\in[-1,-\frac12]$ differ by an angle of order $a$, so \eqref{eq:D} gives $D\ge ca^2$.
\end{proof}

\begin{proof}[Proof for the squared error]
With the weights $w_k$ of $h$ in the Hermite expansion, $\sum_{k\ge1}w_k=1$ and $w_1=1-D$, the excess is $2\sum_{k\ge2}(\rho-\rho^k)w_k\ge2\rho(1-\rho)D$.
\end{proof}

\section{Different persistences}

\begin{proof}[Proof of Theorem \ref{thm:diff}]
(a) The transition operator is $T_{\rho_1}S$, where $T_{\rho_1}$ belongs to equal persistences $\rho_1$ and $S$ is the product of the operators $T_{\rho_i/\rho_1}$ in the single coordinates. Apply Lemma \ref{lem:borell} to $F=1_A$ and $G=S1_B$. This gives \eqref{eq:slice} with $\rho=\rho_1$ and a nonnegative deficit. In the case of equality $S1_B$ is an indicator. So $S1_B$ and $1_B$ have the same variance, and $1_B$ depends only on the coordinates with $\rho_i=\rho_1$. Continue as in the proof of Theorem \ref{thm:rec}.

(b) Let $c_j=2(1-\rho_j)$ and $g(c)=\E\chi(c\xi^2)$. This is increasing and strictly concave with $g(0)=\chi(0)$. Let $Q$ be $m\times n$ with $QQ\T=I_m$. The loss of $Qz$ is
\[
\sum_{i}g\Bigl(\sum_jQ_{ij}^2c_j\Bigr)\ge\sum_i\sum_jQ_{ij}^2\,g(c_j)\ge\sum_{j\le m}g(c_j),
\]
by Jensen's inequality and since the weights $\sum_iQ_{ij}^2$ are in $[0,1]$ with the sum $m$. As the $c_j$ are distinct and $g$ is strictly concave and strictly increasing, equality forces that each row has one nonzero entry and that the $m$ smallest $c_j$ are chosen. For the squared error $g$ is linear, and only the second condition remains.

(c) The loss and the normal law are invariant under rotations of the output. So with rotated coordinates of the output it is enough to treat $h(z)=z$. Let $\rho_i\ne\rho_j$, let $s=z_iz_je^{-\eta(z_i^2+z_j^2)}$ with $\eta>0$, and let $V$ be the vector field with $V_i=\partial_js-z_js$, $V_j=-\partial_is+z_is$ and all other components 0. $V$ and its derivatives are bounded, and the flow preserves the normal law and moves $z$ by $O(t)$ uniformly. Since $|v|^r$ is locally Lipschitz with a gradient of polynomial growth outside 0, the derivative of the loss along the flow at $t=0$ exists by dominated convergence. By exchangeability it is $2\,\E\langle G,V\rangle$ with $G(z)=\E[\nabla\Psi(z-z')\mid z]$. Integration by parts gives
\[
\E\langle G,V\rangle=\E\,s\,(\partial_iG_j-\partial_jG_i)=(\rho_j-\rho_i)\,\E[s\,\Psi_{ij}(\Delta)],\qquad\Delta=z'-z,
\]
with $\Psi_{ij}=r(r-2)|v|^{r-4}v_iv_j$. Here $|\Psi_{ij}|\le C|v|^{r-2}$ is locally integrable, as $n\ge2$ and $r\ge1$, and $\Delta$ has a bounded density. So $\nabla\Psi$ has no singular part at 0 and the integration by parts is justified. For $\eta\to0$ we have $s\to z_iz_j$, and the expectations converge by dominated convergence. Write $z=\frac12(\Sigma-\Delta)$ with $\Sigma=z+z'$, which is independent of $\Delta$ and centred. So $\E[z_iz_j\Psi_{ij}(\Delta)]=\frac14r(r-2)\,\E\bigl[|\Delta|^{r-4}\Delta_i^2\Delta_j^2\bigr]\ne0$. Hence the derivative is not 0 for small $\eta$. Changing the sign of $V$ if necessary, the loss decreases along the flow.
\end{proof}

\section{The sphere}

\begin{proof}[Proof of Theorem \ref{thm:sphere}]
\emph{Sets.} For measurable $A,B\subset\SP$ the double integral of $K$ over $A\times B$ is at most its value for concentric caps of the same measures \cite{bt}. We need the case of equality for $A$ and $B$ with measures in $(0,1)$. For a unit vector $n$ and the reflection $x\mapsto\bar x$ in $n^\perp$ call $x$ with $\langle x,n\rangle>0$ \emph{bad} for $A$ if $x\notin A$ and $\bar x\in A$, and \emph{good} if $x\in A$ and $\bar x\notin A$. If we exchange all bad $x$ with $\bar x$, for both sets, the integral grows by the integral of $K(\langle x,y\rangle)-K(\langle x,\bar y\rangle)>0$ over the pairs of a bad point for one set and a good point for the other set. So in the case of equality almost no such pairs exist.

Let $u_A=\int_Ax$ and $u_B=\int_Bx$. If $x\notin A$ and $y\in A$ are density points of the complement and of $A$ with $\langle x-y,u_B\rangle>0$, take $n$ parallel to $x-y$. Then $A$ has bad points of positive measure, so $B$ has no good ones, and $\langle u_B,n\rangle\le0$, a contradiction. So if $u_B\ne0$, then $A$ is a cap around $u_B$. Hence $u_A\ne0$, a positive multiple of $u_B$, and $B$ is a cap around $u_A$. If $u_A=0$, then also $u_B=0$ by the same argument with exchanged roles. In this case for every $n$ a set with bad points also has good ones, since $\langle u_A,n\rangle=\langle u_B,n\rangle=0$. So for every $n$ one of the sets $A,B$ is symmetric in $n^\perp$. The two sets of such $n$ are closed and cover the sphere, so one of them has interior points. Let $E$ be the set $A$ or $B$ that belongs to it. The orthogonal maps that preserve $E$ up to null sets form a closed group. It contains the products of the reflections for $n$ and $n'$, which are the rotations by twice the angle between $n$ and $n'$ in their plane, for all $n,n'$ in an open set. So its Lie algebra contains $n\wedge w$ for all these $n$ and all $w$, hence everything, and the group contains $SO(d)$. So $E$ has measure 0 or 1, a contradiction.

\emph{Slices.} Equation \eqref{eq:slice} holds with caps in place of half-spaces, where the comparison value is that of $h(z)=z$. Take linearly independent unit vectors $\theta_1,\dots,\theta_d$ for which the slice has no excess, $f_i=\langle h,\theta_i\rangle$ and $c_{ij}=\langle\theta_i,\theta_j\rangle$. The slice functions are $|\cdot|^r$. So there is an $s$ with $|s|<1$ for which the deficit of $(\{f_i>\tau+s\},\{f_i>\tau\})$ is 0 for almost all $\tau$. For each $a\in(-1,1)$ one of $a+s$, $a-s$ is again in $(-1,1)$. By the case of equality $\{f_i>a\}$ is a cap for almost all such $a$, and for all of them by monotone limits. Since $f_i$ has the law of $z_1$, it is $\{\langle u_i(a),z\rangle>a\}$ with a unit vector $u_i(a)$. The caps are nested, so the angle between $u_i(a)$ and $u_i(b)$ is at most $|\arccos a-\arccos b|$, and $u_i$ is continuous.

\emph{Crossing caps.} The measure of the intersection of two caps with the thresholds $a,b$ does not increase with the angle $\alpha\in(0,\pi)$ of their centres, and it decreases strictly where their boundaries cross, that is for
\begin{equation}\label{eq:cross}
a^2+b^2-2ab\cos\alpha<1-\cos^2\alpha .
\end{equation}
For $d\ge3$ project to the plane of the centres, where the uniform law has a density $g(|p|)$. The derivative of the measure in $\alpha$ is $-\int t\,g(\sqrt{b^2+t^2})\dd t$ over $|t_0|<t<\sqrt{1-b^2}$ with $t_0=(b\cos\alpha-a)/\sin\alpha$, and it is 0 if $|t_0|\ge\sqrt{1-b^2}$. The condition $|t_0|<\sqrt{1-b^2}$ is \eqref{eq:cross}. For $d=2$ the arcs have the half-lengths $\beta=\arccos a$ and $\beta'=\arccos b$. Crossing means $|\beta-\beta'|<\alpha<\min(\beta+\beta',2\pi-\beta-\beta')$, and there the intersection has the length $\beta+\beta'-\alpha$. Since $h$ preserves the uniform law, the measure of $\{f_i>a\}\cap\{f_j>b\}$ is that for caps with the centres $\theta_i,\theta_j$. So if \eqref{eq:cross} holds for $\cos\alpha=c_{ij}$, then $\langle u_i(a),u_j(b)\rangle=c_{ij}$. For $a=b=0$ it holds. So the $u_j(0)$ have the Gram matrix of the $\theta_j$ and form a basis.

\emph{Constant centres.} Let $\omega=\min_{i\ne j}\sqrt{1-c_{ij}^2}$. For $|a|<\omega$ and $b=0$ the boundaries cross, so $u_i(a)$ has the same inner products as $u_i(0)$ with the $d-1$ vectors $u_j(0)$, $j\ne i$. Only $u_i(0)$ and its mirror image in the span of these vectors have this property, and these two differ. By continuity $u_i(a)=u_i(0)$. If this is known for $|a|<\omega'$ and all $i$, take $|a|<\min(1,\omega'/\max_{i\ne j}|c_{ij}|)$, or any $|a|<1$ if all $c_{ij}$ are 0, and $b=ac_{ij}$. Then $|b|<\omega'$, and \eqref{eq:cross} is $a^2(1-c_{ij}^2)<1-c_{ij}^2$. So the boundaries cross and $u_i(a)=u_i(0)$ again. After finitely many steps this covers all $|a|<1$. So $f_i=\langle u_i(0),z\rangle$ for all $i$, $h$ is linear and maps the sphere to itself, and $h=Qz$ with $Q\in O(d)$.
\end{proof}

One slice alone is not enough here. On the circle there are nonlinear functions $f$ with the law of $z_1$ whose sets $\{f>a\}$ are nested arcs with moving centres, and they have the same L1 loss as $z_1$.

\section{Numerical checks}

Simulations agree with the formulas within the expected errors: the size of the gain in Theorem \ref{thm:fail} for $r=\frac12$ and $r=\frac14$ and its absence for $r=1$, and the derivative in Theorem \ref{thm:diff} (c) for $r=1,2,3$. For the family in Theorem \ref{thm:stab} (b) with $a=0.2$ the relative excess is $0.0015$ for L1 and $0.021$ for the squared error. For $r=\frac12$ and the best of four simple nonlinear encoders the ratio in Proposition \ref{prop:cubes} is $0.95$, $0.81$ and $0.65$ for $\rho=0.9$, $0.99$ and $0.999$. The program is in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/l1-invariance-gaussian-recovery}.

\section{Scope}

The results concern population losses and exactly normal latent variables and embeddings, or uniform ones in Theorem \ref{thm:sphere}. Theorems \ref{thm:rec}, \ref{thm:fail} and \ref{thm:stab} assume equal persistences. Nothing was trained. Theorem \ref{thm:fail} does not say how much can be gained for $m=n$. Convex losses outside the class $\mathcal C$ are not covered, and neither are losses that are not convex and grow linearly or faster. In the situation of Theorem \ref{thm:diff} we do not determine the global minimizers over all encoders for $m\ge2$. The results do not say which target is best for latent variables that are not normal.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}